\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.08in]{geometry}
\usepackage{tikz}
\definecolor{ink}{RGB}{18,66,106}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Convex cocompact surface subgroups and hyperbolic surface-by-surface groups},
 pdfauthor={Xuyang Peng}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\HH}{\mathbb H}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\T}{\mathcal T}
\newcommand{\CG}{\mathcal C}
\newcommand{\LL}{\mathcal L}
\newcommand{\PML}{\mathbb P\mathcal{ML}}
\newcommand{\X}{\widetilde X}
\newcommand{\Ga}{\Pi}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\PMod}{PMod}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\PD}{PD}
\title{Convex cocompact surface subgroups and\\ hyperbolic surface-by-surface groups}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For every $g\ge 4$ the mapping class group of a closed surface of genus $g$
contains a convex cocompact closed surface subgroup. Consequently there
are word-hyperbolic extensions of closed surface groups by closed surface
groups. We prove that the Kent--Leininger representation of the
figure-eight knot group is convex cocompact on every finitely generated
subgroup without parabolics. More generally, for a hyperbolic
once-punctured torus bundle we prove a criterion for lifts of the Birman
representation through forgetful maps. We use the Cannon--Thurston map
to associate geodesics in hyperbolic three-space to simple chords of
the fiber. When such a geodesic lies in the convex hull of the subgroup,
each endpoint is fixed by a loxodromic element of the subgroup. Acylindricity and a planar estimate for polygons then let us sum the
progress made on individual subintervals in the curve graph. We also construct one-ended convex cocompact amalgams. The
Kent--Leininger surface bundles have signature zero and admit no
complex structure on any finite cover.
\end{abstract}

\section{Introduction}

Let $S_{g,n}$ be the oriented surface of genus $g$ with $n$ punctures,
and write $S_g=S_{g,0}$. We use orientation-preserving mapping classes,
allowing permutations of the punctures in $\Mod$ and fixing them
individually in $\PMod$. A subgroup is \emph{convex cocompact} if it has
a quasiconvex orbit in Teichm\"uller space with its Teichm\"uller metric.
Equivalently, it is finitely generated and an orbit map to the curve
graph is a quasi-isometric embedding
\cite{FM,Shadows,Ham}. A \emph{surface group} below is the fundamental
group of a closed connected orientable surface of genus at least two.

Farb and Mosher constructed convex cocompact free groups and asked
whether there are convex cocompact subgroups that are not virtually
free, in particular closed surface groups \cite[Questions 1.7 and 1.9]{FM}.

\begin{main}\label{thm:exist}
For every $g\ge 4$ there are a closed oriented surface $B$ of genus at
least two and an embedding $j:\pi_1 B\to\Mod(S_g)$ with convex
cocompact image. The fundamental group $D$ of the surface bundle with
monodromy $j$ is word hyperbolic and fits into
\[
  1\longrightarrow\pi_1 S_g\longrightarrow D
    \longrightarrow\pi_1 B\longrightarrow 1 .
\]
\end{main}

A surface group and all its finite-index subgroups have
cohomological dimension two. Thus Theorem~\ref{thm:exist} answers
both questions affirmatively. It also answers Kapovich's extension
question \cite[Questions 1 and 16]{Kap} and the group-theoretic part
of \cite[Question 12.3(b)]{Best}. In the formulation of Reid
\cite[Question 4.7]{Reid} we fix the fiber genus $g\ge 4$ and allow
the base genus to vary. For closed fibers the equivalence between
convex cocompact monodromy with finite kernel and word hyperbolicity
of the extension is due to Farb--Mosher and Hamenst\"adt \cite{FM,Ham}.

\subsection{The representation}
Kent and Leininger \cite[Theorems 1--3]{KL} constructed purely
pseudo-Anosov surface groups and the associated atoroidal bundles.
Here \emph{purely pseudo-Anosov} means that every nonidentity element
is pseudo-Anosov. Their starting point is the figure-eight knot
complement $M_8$ and a type-preserving homomorphism
\[
    \Delta:\Ga=\pi_1 M_8\longrightarrow\Mod(S_{1,3}).
\]
It takes loxodromics to pseudo-Anosovs and parabolics to reducible
mapping classes. In particular it controls the dynamics of each
element of a quasi-Fuchsian subgroup. Convex cocompactness asks for a
single linear lower bound for curve graph displacement in terms of
word length throughout that subgroup.

\begin{main}\label{thm:KL}
For every finitely generated $H\le\Ga$, the following are equivalent.
\begin{enumerate}
\item $H$ contains no parabolics.
\item $\Delta(H)$ is purely pseudo-Anosov.
\item $\Delta(H)$ is convex cocompact.
\end{enumerate}
\end{main}

Theorem~\ref{thm:KL} persists under the fully ramified lifts of
\cite{KL}. In particular it proves the expectation stated after
Theorem~3 of \cite{KL} for the entire family of surface groups.
It also gives an affirmative answer to \cite[Question 1.5]{FM}
for finitely generated purely pseudo-Anosov free subgroups in these
images.

Kent, Leininger and Russell have been working on Gromov hyperbolicity
of the fundamental groups of the Kent--Leininger bundles
\cite[p.~88]{SLM}. Dowdall, Durham, Leininger, Russell and Sisto
\cite{DD} discuss the Kent--Leininger conjecture in their introduction.
They prove hierarchical hyperbolicity for extensions including those
of the Leininger--Reid surface groups, where powers of a multitwist
occur. The existence of negatively curved metrics on the total
spaces in Theorem~\ref{thm:exist} is a separate question
\cite[Question 1.2]{LMR}.

\subsection{Lifting through forgetful maps}
Let $U=S_{1,1}$, fix $z\in U$, and let $M$ be an oriented hyperbolic
three-manifold fibering over the circle with fiber $U$ and monodromy
$\varphi$.
Put $F=\pi_1(U,z)$ and $\Gamma=\pi_1 M$. Pull back the Birman sequence
\[
  1\longrightarrow F\longrightarrow\PMod(U-\{z\})
  \xrightarrow{\ \mathrm{forget}\ z\ }\Mod(U)\longrightarrow 1
\]
over $\langle\varphi\rangle$. This identifies $\Gamma$ with the inverse
image of that cyclic subgroup. Indeed, choosing a representative fixing
$z$ identifies both groups with the same semidirect product by
naturality of point pushing. Denote this inclusion by $\iota$.

\begin{main}\label{thm:lift}
Let $H\le\Gamma$ be finitely generated without parabolics, and let
$Y$ be obtained from $U-\{z\}$ by marking any finite set of additional
points. Suppose that $\rho:H\to\PMod(Y)$ projects to $\iota|_H$ on
forgetting these points. If $\rho(H)$ is purely pseudo-Anosov, then it
is convex cocompact.
\end{main}

The lift need only be defined on $H$. Without extra points this is a
case of Dowdall--Kent--Leininger \cite[Theorem 1.1]{DKL}. Their
hypothesis concerns $\iota(H)$. With extra points a reducible element
of $\iota(H)$ can have a pseudo-Anosov lift. We give a surface subgroup exhibiting this behavior
in Proposition~\ref{prop:forget}. Ryang \cite[Theorem 1.3 and
Corollary 1.5]{Ryang} treats the case of free abelian and more generally
solvable projection after forgetting a point. In the application here,
forgetting the extra point on an index-two subgroup retains a faithful
copy of the surface group.

\begin{proof}[Deduction of Theorem~\ref{thm:KL} from Theorem~\ref{thm:lift}]
The monodromy $f$ of $M_8$ is induced on the torus punctured at $0$ by
$\left(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\right)$.
Take $z$ of period two and let $w=fz$. On the index-two subgroup
$\Ga^{(2)}=\pi_1 M_{f^2}$ of even suspension exponent, $\Delta$
fixes all punctures. A fiber loop $\beta$ pushes the two points along
$\beta$ and $f\beta$, and the suspension generator acts by $f^2$.
Forgetting $w$ therefore gives $\iota$ for $M_{f^2}$, with compatible
markings \cite[Section 1 and Lemma 20]{KL}. This also proves
injectivity on $\Ga^{(2)}$, hence on $\Ga$ by torsion-freeness.

Apply Theorem~\ref{thm:lift} to $H\cap\Ga^{(2)}$ using type
preservation. The curve graph criterion passes in both directions
across finite index. Conversely every nonidentity element of a
torsion-free convex cocompact group is pseudo-Anosov, and type
preservation detects the parabolics.
\end{proof}

\subsection{Proof outline}
We prove Theorem~\ref{thm:lift} by showing that $\rho(H)$ is
undistorted and invoking Bestvina--Bromberg--Kent--Leininger
\cite[Main Theorem]{BBKL}. The group $H$ acts cocompactly on its
convex hull $C\subset\HH^3$. A word of length $n$ for $\rho(h)$
gives a chain of $O(n)$ simple arcs on the fiber, lifted to its
universal cover. Their endpoints map to cusps on the sphere at
infinity. Projecting to $[o,ho]\subset C$ gives a covering of the
segment up to bounded end intervals.

In the point-pushing and ordinary Birman settings, bounded intersections
of hulls play a central role \cite{KLS,DKL}. Here we allow an individual
projection to be arbitrarily long. Far from both ends we see, in the
limit, a complete line in $C$ coming from a simple geodesic. We show
that an irrational minimal lamination would force a peripheral element
to permute a finite nonempty set of translates of $C$. Thus each end
of the line is periodic, with the element chosen separately for each end.

The pseudo-Anosov hypothesis upstairs gives distinct limits in
the boundary of the curve graph of $Y$. A compactness argument turns
this into uniform quasi-geodesic estimates on the pieces. To add their lengths we close up the
sampled orbit by the original word. Acylindricity bounds overlap for
each pair of pieces. A planar argument in a disk filling the resulting
polygon reduces the sum to linearly many pairs. This last step is
independent of mapping class groups.

Sections~\ref{sec:core}--\ref{sec:sum} give the proof.
Section~\ref{sec:closed} proves Theorem~\ref{thm:exist} and counts the
examples. Sections~\ref{sec:amalgam}--\ref{sec:sep} treat one-ended
amalgams, forgetting a point, and separability.
Section~\ref{sec:bundles} studies the total spaces.

\section{Simple lines in a compact convex core}\label{sec:core}

We work under the hypotheses of Theorem~\ref{thm:lift}. The projection
to $\iota(H)$ makes $\rho$ injective. The trivial and cyclic cases
follow from the curve graph criterion, so assume $H$ non-elementary.
We use the complete finite-volume hyperbolic structure on $M$.

\subsection{The core and its translates}
The closed convex hull $C$ of the limit set of $H$ in $\HH^3$ has
compact quotient by $H$. Indeed the alternative in
\cite[Theorem 2.2]{DKL} would give a finite-index subgroup of $H$
which is a fiber group in a finite cover of $M$. The fibration to
$\ZZ$ on this cover has nontrivial kernel on a rank-two cusp group.
This contradicts the hypothesis on $H$. For the original fibration,
the intersection of $F$ with a cusp group is generated by a puncture
loop, as is seen on the boundary torus of a compact core of $M$.
Thus the parabolics in $F$ are precisely the conjugates in $F$ of
nonzero powers of this loop.

Index the translates of $C$ by \emph{left cosets} $aH\in\Gamma/H$,
retaining separate indices even when the translates coincide.
For each compact $D\subset\HH^3$,
\begin{equation}\label{eq:local}
       \#\{aH:aC\cap D\ne\varnothing\}<\infty .
\end{equation}
In fact we may choose $a$ with $aD_0\cap D\ne\varnothing$ for a fixed
compact set $D_0$ with $HD_0=C$, and $\Gamma$ acts properly.
We will use two consequences of compactness.
\begin{itemize}
\item $\partial_\infty C$ misses all parabolic fixed points of $\Gamma$.
A ray to such a point would enter arbitrarily deep cusp neighborhoods,
whereas the projection of $C$ to $M$ is compact.
\item If a fixed point of a loxodromic $b\in\Gamma$ lies in
$\partial_\infty C$, then $b^m\in H$ for some $m>0$. After inverting
$b$ if needed, $b^n o$ stays a bounded distance from a ray in $C$ to
that point for $n\ge 0$. Thus the cosets $b^{-n}H$ repeat by
\eqref{eq:local}.
\end{itemize}

\subsection{Two boundaries of the fiber}
Mark the interior of a compact hyperbolic one-holed torus $X$ with
geodesic boundary by $U$. Its convex universal cover
$\X\subset\HH^2$ has ideal boundary a Cantor set
$K=\partial F\subset\partial\HH^2$. Each complementary interval of
$K$ has as endpoints the ends of a boundary lift. We call such ends
\emph{peripheral}.

We use the continuous $F$-equivariant surjection
\[
                   \kappa:K\longrightarrow\partial\HH^3 .
\]
This is the Cannon--Thurston map of the punctured torus fiber composed
with the quotient identifying the two ends of each boundary lift.
See McMullen \cite[Theorem 1.1]{McM} and the description in
Dicks--Sakuma \cite[Sections 2 and 6]{DS}. In the latter model the
infinite reduced words are the ends of the free product of three
groups of order two. The fiber group has index two in that product,
so its boundary is canonically the same space. The image is the whole
sphere since the non-elementary normal subgroup $F$ of the lattice
$\Gamma$ has full limit set.

The two ends of a boundary lift map to the fixed point of its cyclic
stabilizer. Distinct lifts give distinct cusp points. Otherwise their
stabilizers would commute in a cusp group, forcing their axes in
$\X$ to agree. The peripheral ends are dense in $K$ by minimality of
the boundary action of $F$.

Let $G=\PMod(Y)$. Forgetting the additional points and conjugating the
point-pushing kernel gives an action of $G$ on $F$ by automorphisms.
These automorphisms are induced by based homeomorphisms of the
one-holed torus. One may take smooth representatives on the compact
core and lift them fixing a chosen lift of $z$. Their boundary maps
on $K$ preserve cyclic order, boundary pairs, and the relation of
being joined by a lift of a simple proper arc. An inner automorphism
acts on $K$ by the corresponding deck transformation. For $h\in H$
the action of $\rho(h)$ on $F$ is conjugation by $h$, so
\begin{equation}\label{eq:equiv}
                    \kappa(\rho(h)x)=h\kappa(x).
\end{equation}
Indeed this holds first at peripheral ends by conjugating stabilizers,
and then on $K$ by continuity. We will use the action of all of $G$
on $K$ and only the action of $H$ in \eqref{eq:equiv}.

A complete geodesic $\ell=(x,y)$ in $\X$ with $x,y\in K$ is
\emph{simple} if no $F$-translate crosses it transversely.
If $\kappa(x)\ne\kappa(y)$, write $L(\ell)$ for the complete line
in $\HH^3$ with these image endpoints. Let $\LL$ be the family of
all such $L(\ell)$ with $\ell$ simple. It is $F$-invariant, and also
$H$-invariant by \eqref{eq:equiv} since the action on $K$ normalizes
$F$ and preserves interlacement. It is closed in the space of complete
lines. Indeed, pass to convergent subsequences of both preimage
endpoints in $K$. The limiting endpoints have distinct images if
the image lines converge to a line, and crossing any particular
translate is an open condition.

\subsection{Periodic ends}

\begin{prop}\label{prop:periodic}
Let $L\in\LL$ be contained in $C$. Each end of $L$ is a fixed point
of a loxodromic of $H$. More precisely, each is fixed by a nonzero
power in $H$ of a conjugate in $F$ of a simple closed curve in $X$.
\end{prop}

\begin{proof}
Choose a simple preimage $\ell=(x,y)$ of $L$. Neither endpoint is
peripheral. The closure of its projection to $X$ is a geodesic
lamination $\lambda$ in the interior. To see this, take the closure
of the tangent vectors along the projected line and their reversals.
It is flow invariant, and a crossing of two limiting leaves would
persist for approximating arcs. For the interior assertion put a
boundary lift at $0,\infty$ in the upper half-plane, with generator
$z'\mapsto az'$, $a>1$, and the ends of $\ell$ at $0<u<v$.
If $v/u>a$ the translate crosses $\ell$. Normalizing $u$ to one
shows that $v/u\le a$ keeps $\ell$ a uniform positive distance from
this boundary lift. The same $a$ works for every lift.

By Bonahon--Zhu \cite[Propositions 14 and 17]{BZ}, the recurrent part
$\Lambda$ of $\lambda$ is a simple closed geodesic or an irrational
lamination. Each remaining leaf is asymptotic in each direction to a
half-leaf of $\Lambda$. In the first case the ends of $\ell$ are ends
of lifts of the closed geodesic. Their images are fixed by the
corresponding nonperipheral elements of $F$, which are loxodromic
in $\Gamma$. The power observation following \eqref{eq:local}
proves the proposition in this case.

Suppose $\Lambda$ is irrational. It is minimal. For instance, a
minimal sublamination supports a transverse measure, and the
classification in \cite[Proposition 17]{BZ} gives a unique projective
measure of full support on $\Lambda$. Adding a measure on a proper
sublamination would violate uniqueness. Every lifted leaf of $\Lambda$
is therefore a limit of $F$-translates of any one of its lifted leaves,
allowing reversal. It is also a limit of translates of $\ell$, by the
definition of $\lambda$. Both assertions follow by lifting convergent
tangent vectors in a flow box.

\smallskip\noindent\emph{The complementary region.}
The path completion of $X-\Lambda$ is an annulus with two points
removed from the boundary opposite $\partial X$
\cite[discussion after Proposition 17]{BZ}. In the lift adjoining a
boundary line $B_0$, the other boundary consists of a doubly infinite
chain of leaves. Consecutive sides share an ideal endpoint, the tip
of a spike. A generator $c$ of $\Stab_F(B_0)$ shifts this chain by
two sides (Figure~\ref{fig:crown}). The ideal points of the region are exactly the tips and
the ends of $B_0$. Indeed a compact fundamental piece of the truncated
region, with its two spikes restored, adds just the two tips at
infinity. Both are away from the ends of $B_0$ by the collar bound.
Its translates by $c$ accumulate only at the ends of $B_0$ as the
exponent tends to either infinity.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.94cm,y=.94cm,>=stealth,font=\small]
  \definecolor{sea}{RGB}{26,101,109}
  \definecolor{rust}{RGB}{155,67,27}
  \begin{scope}
    \clip (-.06,-.09) rectangle (11.15,2.65);
    \fill[sea!7] (0,0) rectangle (11.2,2.72);
    \foreach \a in {.009765625,.01953125,.0390625,.078125,.15625,.3125,.625,1.25,2.5,5,10} {
      \draw[draw=sea,fill=white,line width=.75pt]
        (\a,0) arc[start angle=180,end angle=0,radius={.5*\a}];
    }
    \draw[ink,thick,->] (0,0) -- (0,2.6);
    \draw[rust,line width=1.05pt] (1.25,0) arc (180:0:.625);
    \draw[rust,line width=1.05pt] (5,0) arc (180:0:2.5);
  \end{scope}
  \draw[black!60] (-.52,0) -- (11.15,0);
  \node[left,ink] at (0,1.35) {$B_0$};
  \node[below left] at (0,0) {$0$};
  \node[left] at (0,2.46) {$\infty$};
  \foreach \a/\i in {1.25/0,2.5/1,5/2,10/3} {
     \fill[ink] (\a,0) circle (1.45pt);
     \node[below] at (\a,0) {$e_{\i}$};
  }
  \node[rust] at (1.875,.32) {$l_0$};
  \node[sea] at (3.75,.77) {$l_1$};
  \node[rust] at (7.5,2.02) {$l_2$};
  \draw[->,rust,semithick] (1.875,.82)
    .. controls (2.7,2.48) and (4.25,2.59) .. (5.77,1.98)
    node[pos=.49,above] {$c$};
\end{tikzpicture}
\caption{Part of a lifted complementary region, shaded in the upper
half-plane. The peripheral generator $c$ takes $l_0$ to $l_2$.
At $e_1$ the two sides $l_0,l_1$ are asymptotic, which forces their
sets of containing cosets to agree.}
\label{fig:crown}
\end{figure}

If $\kappa$ identifies the ends of a lifted leaf of $\Lambda$, it
does so for every lifted leaf by minimality, equivariance and
continuity. It then identifies all the tips of each chain by
following finitely many consecutive sides. If $\ell$ is outside
$\widetilde\Lambda$, it joins two such tips in a single complementary
region, since its ends are nonperipheral. Thus in all cases
$\kappa(x)=\kappa(y)$ would follow. We conclude that $L(l)$ is a
genuine line for every lifted leaf $l$ of $\Lambda$.

\smallskip\noindent\emph{The cosets containing a line.}
For each such $l$ set
\[
           I(l)=\{aH\in\Gamma/H:L(l)\subset aC\}.
\]
The set is finite by \eqref{eq:local} and nonempty. Indeed, approximate
$l$ by translates $f_n\ell$ with $f_n\in F$. The lines $f_n L$
converge to $L(l)$ and so meet a common compact set. Some coset
$f_nH$ occurs infinitely often, and the corresponding closed translate
contains $L(l)$.

We claim that $|I(l)|$ is constant. Given $l,l'$ take $f_n l\to l'$
as above. All cosets in $f_n I(l)=I(f_n l)$ belong, eventually, to
one finite list by \eqref{eq:local}. On a subsequence this set is
constant, and its members belong to $I(l')$ by closedness.
Thus $|I(l)|\le |I(l')|$, and we can interchange the two leaves.

For consecutive sides $l,l'$ we have the stronger equality
$I(l)=I(l')$. Parametrize the two rays towards the common tip so
that their distance tends to zero. Recenter points tending to the
tip by the same deck transformations $f_n\in F$ in a compact
fundamental set of $\X$. Their tangent vectors approach one another,
so on a subsequence both translated sides converge to the same
lifted leaf $l_*$ of $\Lambda$. Its image is nondegenerate.
Applying the finite-list argument to the union now gives
\[
              |I(l)\cup I(l')|\le |I(l_*)| .
\]
Constancy of cardinality proves equality of the two sets.

Consequently $c$ permutes a single nonempty finite set of cosets.
For some $aH$ and $m>0$ we have $a^{-1}c^ma\in H$, a parabolic.
This contradiction excludes the irrational case.
\end{proof}

\section{Progress in the curve graph}\label{sec:progress}
Fix finite symmetric generating sets for $H$ and $G$, a point $o\in C$
and a vertex $v$ of $Z=\CG(Y)$. We write $d_3,d_Z$ for the metrics
on $\HH^3,Z$. We use hyperbolicity of $Z$ and the loxodromic action of
pseudo-Anosovs \cite{MM}, and Bowditch's acylindricity theorem
\cite[Theorem 1.3]{Bow}. In particular $Y$ has genus one and at least
two punctures. All constants in the estimates for $h\in H$ below are
independent of $h$.

\subsection{A finiteness consequence of acylindricity}

Here is the precise form of acylindricity we need. It will distinguish
the ends of a limiting path and later bound overlaps between different
parts of a finite path.

\begin{lemma}\label{lem:finite}
For every $E\ge 0$ there is $D_E$ with the following property.
Let $a,b$ range over fixed finite subsets of $H$, with
$d_Z(v,\rho(a)v)\ge D_E$. Then only finitely many $u\in H$ can satisfy
\[
  d_Z(v,\rho(u)v)\le E,\qquad
  d_Z(\rho(a)v,\rho(ub)v)\le E .
\]
\end{lemma}
\begin{proof}
Take the acylindricity threshold for displacement $2E$. Fix $a,b$
and one solution $u_0$. For any solution $u$, the element
$\rho(uu_0^{-1})$ moves $v$ and $\rho(a)v$ by at most $2E$,
by comparing the two images of $v$ and of $\rho(b)v$. Acylindricity
and injectivity of $\rho$ give the assertion.
\end{proof}

\subsection{From a word to intervals}
Fix $1\ne h\in H$ and put
\[
       n=|\rho(h)|_G,\qquad D=d_3(o,ho),\qquad J=[o,ho].
\]
Parametrize $J$ by arclength from $o$. For an ideal point of $\HH^3$
use its limiting nearest-point projection to $J$. On a vertical
supporting line in upper half-space, the projection of $\zeta\in\CC$
has height $|\zeta|$, clipped to the range of heights of $J$, with
the usual convention at infinity.

\begin{lemma}\label{lem:arcs}
There are $O(n)$ intervals on $J$ whose union misses a set of bounded
total length. Each interval has endpoints the projections of the two
ends of one line in $\LL$.
\end{lemma}
\begin{proof}
Form a graph with vertices the boundary lifts of $\X$. Join two
distinct vertices if a lift of a simple essential proper arc of $X$
has its two ends on them. The graph is connected. In a lifted
truncated ideal triangulation the three boundary lifts incident to
each hexagon are pairwise joined, and adjacent hexagons share two
of them. The group $G$ acts on this graph by its action on $K$.

On each boundary lift choose the positive end for the boundary
orientation. An edge gives a simple chord between the chosen ends.
Indeed a translate sharing a boundary lift shares the chosen end.
For four distinct boundary lifts, interlacement would force the two
lifts of the same embedded arc to meet in their interiors. This follows
by separating the disk by one arc, since the cyclic order of the four
boundary gaps agrees with that of the chosen ends. Thus each edge
gives a line of $\LL$ joining the two distinct cusp points.

Fix a vertex with cusp point $\xi$ and a path from it to each of its
generator translates. Concatenate translates of these paths using the
prefixes of a shortest word for $\rho(h)$. Reading the cusp points
gives
\[
                \xi=\xi_0,\xi_1,\ldots,\xi_N=h\xi,\qquad N=O(n).
\]
Only the last equality uses \eqref{eq:equiv}. In particular the
prefixes need no action on the sphere at infinity.

The projection of $\xi$ to $J$ is a bounded distance from $o$.
Otherwise some segments from $o$ in $C$ would have directions
converging to the direction of $\xi$ and lengths tending to infinity,
by the projection formula. Closedness would put a ray to $\xi$ in $C$.
Translating by $h^{-1}$ gives the analogous bound at $ho$ for $h\xi$.
The intervals between successive projections cover at least the
segment between the first and last projections.
\end{proof}

\subsection{Limits deep inside one interval}
Choose $p_i\in H$, $0\le i\le\lfloor D\rfloor$, with $p_0=1$ and
$d_3(p_i o,J(i))\le B$ for a fixed cocompactness constant $B$. Put
$z_i=\rho(p_i)v$. Then
\begin{equation}\label{eq:mesh}
       \big|d_3(p_i o,p_j o)-|i-j|\big|\le 2B .
\end{equation}
For bounded $|i-j|$ the increments $p_i^{-1}p_j$ range over a finite
set by properness. In particular $d_Z(z_i,z_{i+1})\le L$ uniformly.
The step from $z_{\lfloor D\rfloor}$ to $\rho(h)v$ has the same bound
after increasing $L$.

Consider a sequence of choices of $h$ and integer centers $i$ whose
distances to both ends of a containing interval of
Lemma~\ref{lem:arcs} tend to infinity. Translate by $p_i^{-1}$
and shift parameter $i$ to zero. On passing to a subsequence the
segments converge on compact sets to a parametrized line $L_0$ in $C$,
since the translated centers are in a fixed compact ball.

The corresponding translated lines of $\LL$ converge to $L_0$.
To see this, use isometries taking the oriented supporting lines of
the recentered segments to the upward vertical through $0$ and the
centers to height one. The isometries can be taken convergent on a
subsequence by compactness of the frames over the ball. The two
projected heights in this normalization tend to zero and infinity.
Removing the clipping can only move the lower height down and the
upper one up. Thus the ideal endpoints tend to $0,\infty$, as required.
It follows that $L_0\in\LL$.

By \eqref{eq:mesh} and a diagonal subsequence we may assume for every
fixed $k\in\ZZ$ that $p_i^{-1}p_{i+k}$ is eventually constant, say
$q_k$. We have $q_0=1$ and
\begin{equation}\label{eq:limit}
 d_3(q_k o,L_0(k))\le B,\qquad
 \big|d_3(q_k o,q_l o)-|k-l|\big|\le 2B.
\end{equation}

\begin{lemma}\label{lem:tails}
The sequences $\rho(q_k)v$ as $k\to+\infty$ and $k\to-\infty$
converge to distinct points of $\partial Z$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:periodic} choose $a$ and $b$ in $H$ attracting
at the positive and negative ends of $L_0$, respectively. Let $\tau$
be the translation length of $a$ in $\HH^3$. For $k\ge 0$,
$q_k o$ stays a bounded distance from $a^{\lfloor k/\tau\rfloor}o$
by \eqref{eq:limit} and asymptoticity of rays. The bound may depend
on the limit line. Properness gives a finite set of right multipliers
relating $q_k$ to these powers. Thus the positive ray in $Z$ stays
a bounded distance, term by term, from a reparametrized orbit of the
pseudo-Anosov $\rho(a)$. It is a quasi-geodesic ray. The same holds
for the negative ray using $b$.

If the limits agree, the two rays fellow travel by hyperbolicity.
For each $k\ge 0$ choose $j(k)\le 0$ so that
$d_Z(\rho(q_k)v,\rho(q_{j(k)})v)\le E$ for a fixed $E$.
Fix an integer $m>0$ so that the positive ray travels at least $D_E$ between
$k$ and $k+m$ for every $k$. The differences $|j(k+m)-j(k)|$
are bounded by the quasi-geodesic inequalities on the two rays.
Hence
\[
       q_k^{-1}q_{k+m},\qquad q_{j(k)}^{-1}q_{j(k+m)}
\]
each range over a finite set by \eqref{eq:limit}. Applying
Lemma~\ref{lem:finite} with these increments forces
$q_k^{-1}q_{j(k)}$ to range over a finite set as well. This contradicts
\eqref{eq:limit} since $k-j(k)\ge k$.
\end{proof}

\subsection{A uniform estimate}
The constants for the two rays just constructed may vary with the
subsequence. We pass from distinct limits to a uniform finite-window
statement. This avoids any bound on the periods in
Proposition~\ref{prop:periodic}.

\begin{lemma}\label{lem:window}
There is an integer $R\ge 1$ such that whenever $i$ is at distance at
least $R$ from both ends of a containing interval of
Lemma~\ref{lem:arcs}, for every $w'\in Z$ there is an integer $k$ with $|k|\le R$ and
\[
                  d_Z(w',z_{i+k})\ge d_Z(w',z_i)+1 .
\]
\end{lemma}
\begin{proof}
Take counterexamples with $R\to\infty$ and recenter as above.
Write $w''=\rho(p_i)^{-1}w'$, which may vary along the subsequence.
For each fixed $k>0$, write $x_\pm=\rho(q_{\pm k})v$. Eventually the
two failures of the inequality imply
\[
       (w''\mid x_\pm)_v\ge \tfrac12(d_Z(v,x_\pm)-1)
\]
for the Gromov product based at $v$. By hyperbolicity,
$(x_+\mid x_-)_v$ is at least the smaller of the right hand sides
minus a fixed constant. This holds for each $k$. The resulting
divergence as $k\to\infty$ contradicts Lemma~\ref{lem:tails}.
\end{proof}

\begin{prop}\label{prop:pieces}
The integer mesh splits into $O(n+1)$ disjoint consecutive blocks,
on each of which $i\mapsto z_i$ is a discrete quasi-geodesic with
uniform constants.
\end{prop}
\begin{proof}
Cut at every unit step that meets a projected endpoint, and at every
uncovered step. There are $O(n+1)$ such steps, and each remaining run
lies in a single projected interval. Here cutting at a step means
placing its two vertices in different blocks.

Let $[u,t]$ be any integer subinterval of a block. Start at
$\lfloor(u+t)/2\rfloor$ and, while at least $R$ from both ends of
$[u,t]$, apply Lemma~\ref{lem:window} with $w'=z_u$. Each move stays
in the subinterval, changes the index by at most $R$, and increases
the distance from $z_u$ by at least one. The process terminates by
finiteness. It takes at least $(t-u)/(2R)-2$ moves to get within $R$
of either end. At exit the distance is at most $LR+d_Z(z_u,z_t)$.
Thus
\[
          (t-u)/(2R)-2-LR\le d_Z(z_u,z_t)\le L(t-u) .
\]
\end{proof}

\section{Adding the lengths of the pieces}\label{sec:sum}

We first control pairwise overlap using the order on the original
segment. Then we prove a polygon estimate that turns this control into
a bound linear in the number of blocks.

\begin{lemma}\label{lem:overlap}
For each $r\ge 0$ there is $B_r$ independent of $h$ and of the two
distinct blocks $I,I'$ of Proposition~\ref{prop:pieces} such that
\[
        \diam\{i\in I:d_Z(z_i,\{z_j:j\in I'\})\le r\}\le B_r .
\]
The diameter here is in the index metric.
\end{lemma}
\begin{proof}
Suppose two such indices $s<t$ have witnesses $s',t'\in I'$, in
either order. Every $z_i$ for $s\le i\le t$ lies within $E=E(r)$ of
some $z_{j(i)}$ between $s'$ and $t'$. Indeed, join consecutive
samples by geodesics and use the Morse lemma for both paths and
thinness of the quadrilateral with the two short connecting sides.
The cost of returning to sample vertices is bounded by $L$.

Choose a positive integer $m$ so that $d_Z(z_i,z_{i+m})\ge D_E$ whenever
$[i,i+m]\subset[s,t]$, using Proposition~\ref{prop:pieces}.
For such $i$ we have $d_Z(z_{j(i)},z_{j(i+m)})\le 2E+Lm$, so the
index differences $|j(i+m)-j(i)|$ are uniformly bounded.
Equation~\eqref{eq:mesh} gives finitely many possibilities for
\[
           a=p_i^{-1}p_{i+m},\qquad
           b=p_{j(i)}^{-1}p_{j(i+m)} .
\]
Translating both comparisons by $\rho(p_i)^{-1}$ shows that
$u=p_i^{-1}p_{j(i)}$ satisfies Lemma~\ref{lem:finite}. Thus
$|i-j(i)|\le d_3(o,uo)+2B$ is bounded uniformly. When $t-s\ge 2m$
take $i=\lfloor(s+t)/2\rfloor$. Since $I'$ misses $[s,t]$,
this bounds $t-s$ as required.
\end{proof}

The next lemma is useful because a direct sum over all pairs would
give a quadratic estimate. Its proof uses the linear filling area
of a hyperbolic graph and planarity of the graph recording which
blocks meet in the filling.

\begin{lemma}[Polygon estimate]\label{lem:polygon}
Let $P$ cyclically ordered positions be labelled by vertices of a
hyperbolic graph. Partition them into $m$ consecutive nonempty blocks.
Suppose that cyclic steps have bounded length, each block is a uniform
discrete quasi-geodesic, and for each $r$ the positions in any block
whose labels are within $r$ of the labels of a specified different
block have index diameter at most $B_r$. Then $P\le A_0 m$, with
$A_0$ depending only on the stated bounds and hyperbolicity.
\end{lemma}

\begin{proof}
The assertion for $m=1$ follows from the closing step and the
quasi-geodesic lower bound. Assume $m\ge 2$ and $P\ge 3$.

\smallskip\noindent\emph{Filling and coloring.}
There is a triangulated disk with the given boundary, with at most
$AP$ triangles and with vertex labels extending the boundary labels
such that each edge has image of length at most $K_0$. Here is a
construction to include repeated labels. Expand each cyclic step to
unit edges along a geodesic, retaining a single edge for a zero step.
A long loop with only unit steps contains a subpath of bounded length
that admits a strictly shorter geodesic replacement. Otherwise it is
a local geodesic at a fixed sufficiently large scale and hence a
uniform quasi-geodesic by the local-to-global theorem, bounding its
length. One may test at integer vertices by increasing the scale by
two. A zero step can be removed together with a neighboring edge,
replacing both by one. For a replacement of length zero retain one
edge with equal labels. Each operation on a long loop thus shortens
it by at least one. Glue in a triangulated polygon between the old
and new subpaths, keeping all new intermediate vertices distinct.
Each such polygon has bounded perimeter and image diameter. Cap the
remaining bounded loop and attach fans between the original edges and
their subdivisions. This gives the asserted disk with constants
independent of the number of labels. Distinct edges may have the same pair of
endpoints at this stage. To get a simplicial disk, subdivide each
interior edge once and cone each subdivided triangle from a new
interior vertex. Give each new vertex the label of an original vertex
of its face. This changes the area bound by a constant factor and
leaves the original boundary intact.

Color the boundary vertices by their blocks. Extend by simultaneous
breadth-first search in the disk graph, giving each new vertex the
color of its parent. Each color class is connected, and each vertex
has a path to its own boundary block of length equal to its distance
from the boundary. Contracting the connected color classes and
removing loops and duplicate edges gives a simple planar graph with
at most $3m$ edges.

\smallskip\noindent\emph{Level arcs.}
For a block of color $i$ with $b_i$ vertices prescribe the values
$0,\ldots,b_i-1$ on them in order. These data are $K_1$-Lipschitz
in the disk graph, uniformly in $i$. In fact the quasi-geodesic
inequality bounds the difference of values by a multiple of the
distance of the labels plus a constant. The edge bound $K_0$ and
the fact that distinct vertices have disk distance at least one give
the claim. Extend the data to the disk vertices by taking the minimum
of prescribed value plus $K_1$ times disk distance, then extend
affinely over the triangles. Denote the function by $u_i$.

Take $0<t<b_i-1$ different from all vertex values of $u_i$. From
the unique crossing of level $t$ along this block follow the level
arc into the disk. It ends on another boundary edge, since the level
avoids vertices and is a union of disjoint arcs and circles.
Strict increase on the block forces that edge to have an endpoint
of another color. The arc therefore meets a triangle with more than
one color. All triangles before the first such triangle have color $i$.

Fix an integer $R>0$. We estimate the measure of the levels in two
classes, summed over $i$.
\begin{itemize}
\item If at least $R$ triangles precede the first mixed triangle,
charge the level to those triangles. Each monochromatic triangle
contributes only to its own color and for a range of levels of length
at most $K_1$. The total measure is at most $K_1 AP/R$.
\item Otherwise the starting vertex of value $\lfloor t\rfloor$
is within $R+2$ disk steps of a vertex of an adjacent color $j$ in the
first mixed triangle. That vertex has distance at most $R+2$ from
the boundary, hence also from its own block. The starting label is
within $r=2K_0(R+2)$ of block $j$. For a fixed ordered pair $(i,j)$
these levels have measure at most $B_r+1$ by the index bound.
There are at most $6m$ ordered adjacent pairs.
\end{itemize}
Adding the two bounds gives
\[
          P-m=\sum_i(b_i-1)
           \le \frac{K_1 AP}{R}+6m(B_{2K_0(R+2)}+1).
\]
Fixing $R>2K_1 A$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lift}]
Close the sequence of integer samples by the step to $\rho(h)v$
and then by traversing in reverse the orbit path of the prefixes of
a shortest word for $\rho(h)$. Use singleton blocks for the additional
positions, omitting the repeated final vertex. There are $O(n+1)$
blocks and the closing steps are uniformly bounded. For two sampled
blocks apply Lemma~\ref{lem:overlap}. Proximity to any singleton has
bounded index diameter on a quasi-geodesic block by its lower
bound. Lemma~\ref{lem:polygon} therefore gives
\[
           d_3(o,ho)\le \lfloor D\rfloor+1\le P=O(n+1).
\]
By the proper cocompact action of $H$ on $C$,
$|h|_H=O(|\rho(h)|_G+1)$. The other inequality follows from finite
generation. As $G$ has finite index in $\Mod(Y)$, the subgroup
$\rho(H)$ is undistorted in $\Mod(Y)$. It is finitely generated and
purely pseudo-Anosov, so \cite[Main Theorem]{BBKL} proves convex
cocompactness.
\end{proof}

\section{Closed fibers and the number of surface groups}\label{sec:closed}

\subsection{Branched covers}
Call a cover of the torus branched over the three marked points
\emph{fully ramified} if every point over each marked point has local
degree at least two. By \cite[Propositions 22--23]{KL}, for every
$g\ge 4$ there is such a cover $p:S_g\to T^2$, and for each such
cover there are a finite-index subgroup $L\le\PMod(S_{1,3})$ and
an injective lift
\[
 p^*:L\longrightarrow\Mod(S_g)
\]
preserving pseudo-Anosov type in both directions. Pullback of marked
complex structures gives a $p^*$-equivariant isometric embedding of
Teichm\"uller spaces. For instance in genus four one can take the
degree-three cyclic cover given by sending all three positive
meridians to $1\in\ZZ/3$ and both handle generators to zero. Its
Euler characteristic is $-6$.

Fix such $p,L$ and put
\[
 \Gamma_g=\Ga^{(2)}\cap\Delta^{-1}(L),\qquad
 j_g=p^*\circ\Delta|_{\Gamma_g}.
\]
In particular, $\Gamma_g$ is a finite-index subgroup of $\Ga$.

\begin{cor}\label{cor:lift}
For each finitely generated $H\le\Gamma_g$, $j_g(H)$ is convex
cocompact if and only if it is purely pseudo-Anosov, or equivalently
if and only if $H$ has no parabolics.
\end{cor}
\begin{proof}
Type preservation identifies the last two conditions. If $H$ has
no parabolics, Theorem~\ref{thm:KL} gives
a quasiconvex orbit in $\T(S_{1,3})$. Its image is a quasiconvex
orbit in $\T(S_g)$ by uniqueness of Teichm\"uller geodesics. Conversely, convex
cocompactness implies the pseudo-Anosov condition by torsion-freeness.
\end{proof}

The quasiconvexity argument works for any homomorphic choice of
lifts on a subgroup where they exist. Indeed the pullback map is
equivariant for every such choice, since deck transformations fix
its image pointwise. One can equally well pass to a further
finite-index subgroup of the base before lifting.

\begin{proof}[Proof of Theorem~\ref{thm:exist}]
The cusped finite-volume manifold $\HH^3/\Gamma_g$ has quasi-Fuchsian
closed surface subgroups, for instance by \cite[Theorem 1.1]{HRW}.
An explicit family of cocompact plane stabilizers is given in
Lemma~\ref{lem:planes} below. Take $H=\pi_1 B$ to be any such subgroup
and use Corollary~\ref{cor:lift}. The pullback of the Birman sequence
for a single marked point on $S_g$ along $j_g|_H$ gives the asserted
extension. This is the fundamental group sequence of the bundle with
this monodromy, since bundles with fiber $S_g$, $g\ge 2$, are classified
by monodromy and the fiber group is centerless. The extension theorem
of \cite{FM,Ham} gives word hyperbolicity.
\end{proof}

\subsection{Counting up to ambient commensurability}

Two subgroups are \emph{commensurable in} an ambient group if a
conjugate of one has intersection of finite index in both. For our
fixed $j_g$ let $N_g(h)$ count $\Mod(S_g)$-commensurability classes
represented by convex cocompact surface subgroups of $j_g(\Gamma_g)$
of genus at most $h$.

\begin{theorem}\label{thm:count}
There are constants $c_g,C_g>0$ for the chosen lift such that for
all sufficiently large $h$,
\[
                 (c_g h)^{2h}\le N_g(h)\le (C_g h)^{2h}.
\]
\end{theorem}

Han, Rao and Wan \cite[Theorem 1.1 and Section 4]{HRW} count
quasi-Fuchsian surface subgroups in cusped manifolds and derive a
lower bound for purely pseudo-Anosov surface groups. We use their
three-manifold theorem on the \emph{fixed cover} $\HH^3/\Gamma_g$.
In this way genus is measured after imposing liftability. We give
the multiplicity argument in detail, following the two stages of
\cite[Sections 4--5]{KL}. The bound for the second stage uses the
integral cup pairing on a single Riemann surface.

\begin{lemma}\label{lem:packing}
Let $T\subset\T(S_g)$ be the image of $\T(S_{1,3})$ under pullback
by $p$. For each $x\in\T(S_g)$ the number of cosets
$a p^*(L)$, $a\in\Mod(S_g)$, with $x\in aT$ is uniformly bounded
independently of $x$.
\end{lemma}
\begin{proof}
Represent $x$ by a marked Riemann surface $X_x$. Each coset in
question supplies a holomorphic map $f:X_x\to E$ of degree
$d=\deg p$ to an elliptic curve, topologically $p\circ a^{-1}$ in
suitable markings. We first bound the number of such maps up to
biholomorphisms of the target.

Write $\omega$ for the integral cup pairing on $H^1(X_x;\RR)$.
The plane $V=f^*H^1(E;\RR)$ is invariant under the Hodge star, so its
orthogonal projection $P_V$ for the Hodge metric is also projection
along its symplectic orthogonal. If $u,v$ are pulled back from an
integral symplectic basis, $\omega(u,v)=d$, and
\[
        P_V(w)=\frac{\omega(w,v)u+\omega(u,w)v}{d}.
\]
Thus the matrices in any integral basis have entries in
$d^{-1}\ZZ$. For distinct planes the Hilbert--Schmidt norm in the
Hodge metric satisfies
\[
       \|P_V-P_W\|_{\rm HS}^2=4-2\tr(P_VP_W)\ge 2/d^2 .
\]
Every projection has norm $\sqrt{2}$. Packing in a Euclidean space
of dimension $(2g)^2$ gives a bound depending only on $g,d$.

For a given plane fix a nonzero form $\eta$ on the associated
complex line of holomorphic one-forms. Normalize the target
differential of each map to pull back to $\eta$. The period group
$\Lambda_\eta$ of $\eta$ then lies in the target lattice $\Lambda_E$ with rank
two, since $f$ has nonzero degree and hence is surjective on rational
first homology. Integrating $\eta$ factors the map through
$\CC/\Lambda_\eta$. Thus $[\Lambda_E:\Lambda_\eta]\le d$. There are boundedly many such
overlattices, all lying in $(1/d!)\Lambda_\eta$. For each, integration
determines the map up to translation.

Finally suppose two maps are equivalent. The target isomorphism
permutes the branch values in the markings. On choosing representative
markings realizing the two maps, this gives a homeomorphism of the
marked torus lifting to the change of markings upstairs. Thus the
two coset representatives differ on the right by a class in the
group of all lifts of mapping classes preserving the branch set.
This group contains $p^*(L)$ with finite index. Indeed downstairs
$L$ has finite index, and lifts of a fixed class differ up to isotopy
by deck transformations, since an isotopy relative to the branch set
lifts. This proves the uniform bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
By Corollary~\ref{cor:lift} the surface groups being counted come
precisely from quasi-Fuchsian surface groups in $\Gamma_g$. Indeed a
closed surface subgroup without parabolics has compact convex core
by Section~\ref{sec:core}, and is therefore quasi-Fuchsian. The upper
bound now follows from the conjugacy bound of \cite[Theorem 1.1]{HRW}.
For the lower bound it suffices by the same theorem to bound the
number of $\Gamma_g$-commensurability classes contributing to one
ambient class.

First work in $L$. Forgetting $w$ maps $\Delta(\Gamma_g)$
isomorphically onto a finite-index subgroup $Q$ of the inverse image
of $\langle f^2\rangle$ under
\[
   \PMod(S_{1,2})\longrightarrow\Mod(U)\cong\SL_2(\ZZ).
\]
Every surface subgroup of $Q$ projects to an infinite subgroup of
$\langle f^2\rangle$, since the kernel is free. Hence any conjugator
in $L$ witnessing commensurability between two such surface images
projects in $\SL_2(\ZZ)$ to the commensurator of $\langle f^2\rangle$.
This is a finite extension of $\langle f^2\rangle$ by virtual freeness
of $\SL_2(\ZZ)$, or by considering the axis in its Bass--Serre tree.
The possible conjugators after forgetting $w$ thus lie in boundedly
many left cosets of $Q$. Fix one target subgroup. Two conjugators
in the same coset identify their sources up to commensurability
in $Q$. This bounds the multiplicity at the first stage.

Now fix a target subgroup upstairs and a point $x$ on the
Teichm\"uller axis of a nonidentity element $s$ of it. If $a$ conjugates
another counted group to one commensurable with the target, a positive
power of $s$ belongs to this conjugate. Its axis lies in $aT$, since
the corresponding pseudo-Anosov downstairs has an axis and the
equivariant isometric embedding takes it to the unique axis upstairs.
Thus $x\in aT$. By Lemma~\ref{lem:packing} only boundedly many cosets
$a p^*(L)$ occur. Conjugators in the same coset again identify sources
up to $p^*(L)$-commensurability. Both multiplicities are independent
of $h$ and are absorbed by decreasing $c_g$.
\end{proof}

\begin{cor}\label{cor:quotients}
For any epimorphism $j_g(\Gamma_g)\to Q$ to a finite group, every
subgroup of $Q$ is the image of a convex cocompact surface group.
\end{cor}
\begin{proof}
Apply Lafont--Rao--Sun \cite[Theorem 1.1]{LRS} to the induced
epimorphism from the lattice $\Gamma_g$. They realize the prescribed
subgroup by a quasi-Fuchsian surface group. Apply
Corollary~\ref{cor:lift}.
\end{proof}

\section{Planes and one-ended amalgams}\label{sec:amalgam}

Theorem~\ref{thm:KL} also applies to groups whose boundaries contain
many circles. We use a collection of totally geodesic surfaces in
the same finite cover of $M_8$.

\begin{theorem}\label{thm:amalgam}
For $g\ge 4$ and $r\ge 2$, the group $j_g(\Gamma_g)$ contains a
one-ended convex cocompact subgroup of the form
\[
                    K_1 *_A K_2 *_A \cdots *_A K_r ,
\]
where each $K_i$ is a surface group and $A$ is generated by a simple
closed geodesic in each surface. Its boundary embeds equivariantly in
$\PML(S_g)$ and contains $r$ circles meeting pairwise in the same two
points. The group is neither virtually free nor virtually a surface
group. Its extension by $\pi_1 S_g$ is word hyperbolic.
\end{theorem}

This gives a family of examples for both parts of
\cite[Question 4.11]{Reid}.

\subsection{A pencil of planes}
Use the upper half-space model and a realization of $\Ga$ in
$\PSL_2(\mathcal O)$, where $\mathcal O=\ZZ[(-1+i\sqrt3)/2]$ is the
ring of Eisenstein integers \cite[Section 3.1]{Thurston}. Put
$k=\QQ(\sqrt{-3})$. For $c\in 4\ZZ$ let $P_c$ be the plane with
boundary circle
\[
                    |z-c|^2=c^2-c+2 .
\]
Any two distinct planes in this family intersect in the same line
$J_*$ with endpoints $(1\pm i\sqrt7)/2$.

\begin{lemma}\label{lem:planes}
For any finite-index subgroup $\Gamma'\le\Ga$, the stabilizer of
$P_c$ in $\Gamma'$ preserving its orientation acts cocompactly on
$P_c$.
\end{lemma}
\begin{proof}
The integer $d_c=c^2-c+2$ is $2$ modulo $4$, hence is not a norm
from $k$. Indeed $a^2-ab+b^2$ is even only if both $a,b$ are even,
so the $2$-adic valuation of every nonzero norm from $k$ is even.
The circle misses $k\cup\{\infty\}$, as do all its Bianchi group
translates. This excludes every cusp, since a parabolic matrix over
$k$ has its unique fixed point in $\mathbb P^1(k)$.

Transforming the Hermitian equation by a determinant-one inverse
matrix gives equations for these translates of the form
\[
 A|z|^2+2\operatorname{Re}(\overline b z)+C'=0,\qquad
 A,C'\in\ZZ,\quad b\in\mathcal O,\quad AC'-|b|^2=-d_c .
\]
Here $A\ne 0$, since infinity is excluded. Their radii are
$\sqrt{d_c}/|A|$. Meeting a fixed compact set in $\HH^3$ bounds
$|A|$ and the center, hence all coefficients. This proves local
finiteness. In every cusp chart we can first send the cusp point to
infinity by a Bianchi element, since $\mathcal O$ is Euclidean.
The same upper bound $\sqrt{d_c}$ for heights in these coordinates
shows that the projection of $P_c$ misses sufficiently deep cusps.

The truncated quotient is compact. Move each point of $P_c$ by
$\Gamma'$ into one fixed compact set upstairs. Only finitely many
image planes occur. Composing with fixed elements returning them to
$P_c$ proves cocompactness of the stabilizer, and passing to its
orientation subgroup preserves cocompactness.
\end{proof}

\subsection{A surface group with reducible projection}\label{sec:example}
We specify a marking in which $P_0$ illustrates the role of the extra
puncture in Theorem~\ref{thm:lift}.

\begin{prop}\label{prop:forget}
There is a cocompact Fuchsian subgroup of $\Ga^{(2)}$ whose
$\Delta$-image is convex cocompact but whose image after forgetting
$w$ contains a nonidentity reducible element. The same holds on every
finite-index subgroup of this surface group.
\end{prop}
\begin{proof}
Choose a free basis $a,b$ of the fiber and a suspension letter $t$
acting by $a\mapsto aba$, $b\mapsto ba$. These Nielsen transformations
give the required monodromy on homology, hence the correct outer
automorphism of the rank-two free group. Put $d=i\sqrt3$ and
$u=(1+d)/2$. A marking of the complete representation, up to complex
conjugation, is
\[
 A=\begin{pmatrix}0&1-u\\-u&2-u\end{pmatrix},\qquad
 B=\begin{pmatrix}1+2u&-3+2u\\u-1&-u\end{pmatrix},\qquad
 T_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix}
\]
for $a,b,t$, respectively. We verify the marking. The matrices have
determinant one and satisfy
$T_0AT_0^{-1}=ABA$, $T_0BT_0^{-1}=BA$, and $\tr[A,B]=-2$.

In the complete holonomy choose signs of determinant-one lifts to
make the two relations exact, first choosing the sign for $a$ by the
second relation, then that for $b$ by the first. The commutator is
parabolic with trace $-2$, since trace $2$ would make the pair
reducible. Writing $x,y,z'$ for the traces of $a,b,ab$, the relations
and the commutator trace identity give
\[
       z'=y,\qquad x=xy-y,\qquad x^2+y^2+(z')^2=xyz'.
\]
Thus $y^2-3y+3=0$ and $x=3-y$, since $y\ne0$. Our matrices realize
one of the two conjugate choices. The three traces determine the
irreducible pair up to conjugacy. Indeed diagonalize the first matrix,
use $y,z'$ for the diagonal entries of the second, and use determinant
one and diagonal conjugation for the two nonzero off-diagonal entries.
The conjugating matrix for the suspension is then unique up to sign.

The word $ab^2$ represents a simple curve, obtained from $a$ by
twisting twice about $b$ with a suitable sign. Direct multiplication
gives
\[
                   AB^2=\begin{pmatrix}d&-2\\2&d\end{pmatrix}.
\]
Its fixed points are $\pm i$ and its square is a pure hyperbolic
translation, since the square has real trace $-14$. Hence
$t(ab^2)^2t^{-1}$ translates along the axis with ends $-1\pm i$ in
$P_0$. This fiber element lies in the orientation-preserving plane
stabilizer in $\Ga^{(2)}$, a surface group by
Lemma~\ref{lem:planes}. It pushes $z$ along the square of a simple
curve after forgetting $w$, and so fixes an essential parallel curve.
Every finite-index subgroup contains a nonzero power of it. The full
image under $\Delta$ is convex cocompact by Theorem~\ref{thm:KL}.
\end{proof}

\subsection{Gluing with wide collars}
\begin{proof}[Proof of Theorem~\ref{thm:amalgam}]
Take $c=0,4,\ldots,4(r-1)$ and denote the orientation-preserving
plane stabilizers in $\Gamma_g$ by $W_1,\ldots,W_r$. They are surface
groups by Lemma~\ref{lem:planes} and torsion-freeness.
The stabilizer of $J_*$ in each $W_i$ is the same infinite cyclic
group $A$ of pure translations along $J_*$ in $\Gamma_g$.
Indeed a line reversal fixes a point, and an orientation-preserving
plane isometry translating the line has trivial normal rotation in
$\HH^3$. Conversely a pure translation preserves each oriented plane.
To obtain a nonidentity element, recenter a sequence escaping along
$J_*$ by distinct elements of $W_1$ in a fixed compact set. Local
finiteness gives only finitely many simultaneous images of the other
planes. Two moves with equal lists yield a nonidentity element
preserving all the planes, whose square belongs to every $W_i$.
Discreteness gives cyclicity.

Given $T_1>0$, choose $K_i\le W_i$ of finite index containing $A$ so
that distinct $K_i$-translates of $J_*$ are at distance at least $T_1$
in the plane. There are only finitely many double cosets $AuA$ outside
$A$ with $d(J_*,uJ_*)<T_1$. In fact, using powers of the generator
on the two sides, we can arrange that $u$ takes a point of a compact
fundamental segment within $T_1$ of that segment. Properness gives
finiteness. Exclude representatives of these double cosets by Scott's
separability theorem for surface groups, as recalled in
\cite[Section 5.4]{FW}. In particular $J_*/A$ projects to a simple
closed geodesic in each quotient.

Identify the $r$ compact surfaces along this common geodesic. The
normal form theorem applied to the star of groups with central group
$A$ gives the stated amalgam and describes the universal cover as a
tree of planes joined along complete lines, with $r$ planes incident
to each joining line. The lifted path metric is proper and geodesic.
Each plane is convex, as one sees by projecting each adjacent branch
onto its attaching line and iterating along the tree. Equivalently
each finite subtree is obtained by gluing hyperbolic planes along
convex lines. The inclusions $K_i\hookrightarrow\Gamma_g$ give a
homomorphism from the amalgam and an equivariant development to
$\HH^3$, isometric on each plane.

There is a positive lower bound $\theta$ for the angle between any
two transverse rays normal to the line and lying in different planes
of the original configuration. This same bound works for the angle
at every change of plane of a developed intrinsic geodesic. Indeed
the incident configuration is a translate of the original one. The
two outward unit tangents have opposite components along the joining
line by first variation. If their common component magnitude is $s$
and the angle between their transverse directions is $\beta$, their
inner product is
\[
                -s^2+(1-s^2)\cos\beta\le\cos\beta .
\]
A geodesic following a joining line for a nontrivial interval cannot
turn off it at an interior parameter, by straightening in one plane.
Between changes of plane it traverses distinct joining lines at
distance at least $T_1$.

By the hyperbolic cosine rule every developed subpath with at most
one corner is a $(1,C_\theta)$-quasi-geodesic. The angle bound is
independent of $T_1$. Choose $T_1$ larger than the local-to-global
scale for these constants in $\HH^3$. The development is then a
quasi-isometric embedding. The deck action is proper and cocompact,
so the group orbit in $\HH^3$ is quasi-isometrically embedded as well.
The kernel is finite, hence trivial since a finite-order element of a
tree of groups is conjugate into a vertex group. The image is convex
cocompact in $\HH^3$ and contains no parabolics.

The plane boundaries embed in the group boundary. The original $r$
circles meet as asserted, as can be seen on the sphere at infinity
of $\HH^3$. The union of all plane boundaries is connected by the
incidence tree and is dense by minimality of the action on the
boundary. This proves one-endedness. Two distinct embedded circles
already exclude a circle boundary, and one circle excludes a totally
disconnected boundary. Apply Corollary~\ref{cor:lift},
\cite[Theorem 1.1]{FM} for the equivariant embedding into $\PML(S_g)$,
and the extension theorem for word hyperbolicity.
\end{proof}

\section{Separability before branching}\label{sec:sep}

A subgroup is separable if it is closed in the ambient profinite
topology. Reid \cite[Questions 3.5--3.6]{Reid} asks about separability
of convex cocompact subgroups and surface subgroups in closed-surface
mapping class groups. See Hagen--Sisto \cite{HS} for free examples
in that setting. On the punctured surface the forgetful projection
in Theorem~\ref{thm:lift} gives the following result.

\begin{prop}\label{prop:sep}
Let $H\le\Gamma$ be any finitely generated subgroup, and let $\rho$
be a lift of $\iota|_H$ as in Theorem~\ref{thm:lift}, without
assumptions on parabolics or mapping class types. Then $\rho(H)$ is
separable in $\Mod(Y)$ and inherits its full profinite topology.
In particular the same conclusions hold for every finitely generated
subgroup of $\Delta(\Ga)$ in $\Mod(S_{1,3})$.
\end{prop}
\begin{proof}
Write $P=\PMod(U-\{z\})$ and identify $\Gamma$ with $\iota(\Gamma)$.
In $P$ this is the inverse image of a cyclic subgroup of
$\SL_2(\ZZ)$, a virtually free group. Thus $\Gamma$ is separable in
$P$ by subgroup separability of virtually free groups.

To check the induced topology, take any finite-index $V\le\Gamma$.
Choose a characteristic finite-index subgroup $F_0\le F$ contained
in $V\cap F$, by finite generation of $F$. Then $F_0$ is normal in
$P$ and $P/F_0$ is finite-by-virtually-free, hence virtually free
by splitting over a finite-index free subgroup. The image of $V$
is finitely generated and separable there. Thus $V$ is closed in $P$
and open in the induced topology on $\Gamma$, since its complement
in $\Gamma$ is a finite union of closed cosets.

Hyperbolic three-manifold groups are subgroup separable
\cite[Section 5.4]{FW}. Thus $H$ and all its finite-index subgroups are closed
in $\Gamma$ and hence in $P$. In particular $H$ inherits its full
profinite topology from $P$, and therefore also via $\rho$ from
$G=\PMod(Y)$.

For clarity, let $\pi:G\to P$ forget the extra points. If $x\in G$
is in the closure of $\rho(H)$ then $\pi(x)\in H$. Multiplying
by $\rho(\pi(x))^{-1}$ reduces to $x\in\ker\pi$. Given a finite
quotient of $G$ with kernel $N$, put $V=\rho^{-1}(N)$. Choose a
finite-index subgroup $P_0\le P$ with $P_0\cap H\subseteq V$ by the
induced topology just proved. The open set $xN\cap\pi^{-1}(P_0)$
meets $\rho(H)$, necessarily in $N$. Hence $x\in N$ for every such
$N$, and $x=1$ by residual finiteness of mapping class groups.

Finite-index subgroups inherit the full profinite topology and are
open and closed. This passes the result to $\Mod(Y)$. For a
finitely generated subgroup of $\Delta(\Ga)$ intersect first with
$\Delta(\Ga^{(2)})$ and apply the result just proved. The original
subgroup and each of its finite-index subgroups are finite unions
of cosets of subgroups obtained in this way.
\end{proof}

\section{The total spaces}\label{sec:bundles}

\subsection{Signature and complex structures}
Lafont--Miller--Ruffoni \cite{LMR} use null-homology in $M_8$ to
obtain signature zero for arbitrary base surfaces in the construction
and a special infinite family of branched covers. Lafont--Rao--Sun
\cite[Corollary 6.1 and the ensuing discussion]{LRS} obtain infinitely
many base surfaces for each acceptable cover. Kent--Leininger
\cite[Theorem 2]{KLstructure} exclude complex structures for regular
allowable covers. The calculation below works for every base and
every compatible lift, including irregular covers. Its key input is
the rational vanishing of the vertical Euler class of a marked
torus bundle.

\begin{theorem}\label{thm:signature}
Let $E\to B$ be an oriented bundle with closed fiber of genus at
least two over a closed oriented surface. Suppose its monodromy lifts
a marked torus monodromy through a fixed finite branched covering of
the torus with all branch values marked. Then $\sigma(E)=0$.
For the bundles obtained from quasi-Fuchsian surface subgroups by
the fully ramified Kent--Leininger construction, no connected finite
cover of $E$ admits a complex structure.
\end{theorem}

\begin{proof}
We may pass to a finite base cover to make the monodromy pure, by
multiplicativity of signature under finite covers. Denote the marked
torus bundle by $V$. We first explain how to realize the monodromy
data by a fiberwise branched map $q:E\to V$ which is holomorphic on
each fiber.

Over the universal cover of $B$ choose a smooth equivariant map to
the Teichm\"uller space of the marked torus. This amounts to choosing
a section of a bundle with contractible fiber. Pull back the universal
marked family, then pull back the fiber complex structures through
the fixed branched covering in the markings. Locally in the parameter
one uses smoothly varying marked identifications with the reference
torus. Off the branch points the charts lift by covering maps, and
at a point of local degree $m$ a centered fiber coordinate downstairs
has the form $\zeta^m$ in a coordinate upstairs. Changes of centered
coordinates lift smoothly in the parameter by taking local roots of
nonvanishing factors. This gives a smooth family of branched maps.

For each deck transformation of the base the prescribed class
downstairs is realized between the corresponding fibers by a
biholomorphism. It lifts in the prescribed class upstairs by lifting
an isotopy relative to the branch values. The lift extends
holomorphically in the power coordinates. These representatives
are unique in their classes, since the torus has a marked point
and the upper genus is at least two. Hence they satisfy the cocycle
identities. They depend smoothly on the parameter, as is seen
downstairs in marked elliptic coordinates and upstairs by local
lifting. Descent realizes $q$, with the given upper bundle by the
classification of surface bundles by monodromy.

Write $T_v$ for vertical tangent. On $V$, evaluation identifies
$T_v^*V$ with the pullback of the line of fiberwise holomorphic
one-forms on the base, since such a nonzero form has no zeros on
a torus. This line comes from the moduli stack of elliptic curves
by retaining one marked point as origin. Its rational first Chern
class vanishes because the upper half-plane is contractible and
$\SL_2(\ZZ)$ is virtually free. Thus $e(T_vV)=0$ over $\QQ$.

Let $R_i$ be the disjoint connected ramification multisections and
$m_i$ their local degrees. The vertical differential of $q$ has zero
divisor $\sum_i(m_i-1)R_i$, so
\[
       e(T_vE)=q^*e(T_vV)-\sum_i(m_i-1)\PD[R_i].
\]
Along $R_i$ its first nonzero local term gives an isomorphism
\[
           (T_vE|_{R_i})^{\otimes m_i}\cong q^*T_vV|_{R_i}.
\]
The normal bundle of $R_i$ is $T_vE|_{R_i}$ since $R_i$ is transverse
to the fibers. Consequently every $R_i$ has self-intersection zero,
and disjointness gives $e(T_vE)^2=0$ rationally. Splitting $TE$ as
the sum of $T_vE$ and the pullback of $TB$, the signature theorem gives
\[
           3\sigma(E)=\langle p_1(TE),[E]\rangle
                     =\langle e(T_vE)^2,[E]\rangle=0 .
\]

Equivalently one can apply Viro's signature formula
\cite{Viro}, also valid for locally flat branch surfaces
\cite[Theorem 1]{GKS}. The torus bundle has signature zero by the same
tangent bundle splitting, and all correction terms vanish by the
normal bundle calculation above.

Now take a Kent--Leininger bundle as stated. A connected finite cover
is again a surface bundle over a surface, with both genera at least
two. Indeed the components of the lifted fibers form a finite cover
of the base, as is seen in bundle charts. The new total space has
signature zero and word-hyperbolic fundamental group by
Theorem~\ref{thm:KL}, the lifting argument of
Section~\ref{sec:closed}, and finite index. By Kotschick
\cite[Theorem 4]{Kot}, a complex structure in either orientation would
imply finite monodromy. A further finite base cover would be a product,
giving a subgroup $\ZZ^2$ of a word-hyperbolic group.
\end{proof}

\subsection{Horizontal transport and curvature}
Zeghib \cite[Theorem F]{Zeg} excluded nontrivial geodesic plane
fields on compact negatively curved manifolds. This rules out
Riemannian submersions there, since their horizontal distributions
are geodesic. See also Lytchak \cite[Theorem 1.1]{Lyt} for singular
Riemannian foliations. For our fibers one can locate an obstruction
along \emph{each} complete base geodesic, using only the corresponding
mixed planes. We include the acceleration term for general bundle
metrics.

\begin{prop}\label{prop:metric}
Let $\pi:E\to B$ be a smooth bundle of closed manifolds whose fibers
are closed connected oriented surfaces of nonzero Euler characteristic.
Give $E$ any Riemannian metric. Along a smooth regular curve
$\gamma:\RR\to B$ let $X$ be the orthogonal horizontal lift of its
velocity and $a=\nabla_X X$ the acceleration along the lifted curves.
At some time, at some point of that fiber, there is a nonzero vertical
vector $J$ such that
\[
          K_E(X,J)|X|^2|J|^2
          \ \ge\ |\nabla_J X|^2+\langle\nabla_J a,J\rangle .
\]
In particular, if $\pi$ is a Riemannian submersion, over every complete
unit-speed base geodesic some mixed plane containing the horizontal
velocity has nonnegative sectional curvature.
\end{prop}
\begin{proof}
Let $P_t:F_0\to F_t$ denote horizontal transport and let $g_t$ be
the induced fiber metric pulled back to $F_0$. Compactness gives
transport on each bounded time interval and a uniform bound on the
total areas. Vary the initial point in direction $v\in T_xF_0$, and
put $J(t)=D_xP_t(v)$. Along the variation $\nabla_X J=\nabla_J X$.
Commuting derivatives gives
\[
 \tfrac12\ddot g_t(v,v)
       =|\nabla_J X|^2+\langle\nabla_J a,J\rangle
            -K_E(X,J)|X|^2|J|^2 .
\]
All derivatives here are taken along the family of lifts.

If the claimed inequality failed everywhere then $\ddot g_t$ would
be positive definite everywhere. If $\dot g_{t_0}$ were positive
definite at one point, on a small open set we would have
$\dot g_{t_0}\ge\epsilon g_{t_0}$ for some $\epsilon>0$. For $t>t_0$
this would imply $g_t\ge(1+\epsilon(t-t_0))g_{t_0}$ there, contradicting
the area bound. Reversing time excludes negative definiteness.
Semidefiniteness at a point would give definiteness there a moment
later or earlier. Thus $\dot g_0$ is everywhere indefinite and its
positive eigenspace relative to $g_0$ defines a continuous line field
on $F_0$. On the orientation double cover of the line field this gives
a nowhere vanishing vector field, contradicting the Euler characteristic.
For a Riemannian submersion horizontal lifts of geodesics have $a=0$.
\end{proof}


\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{3pt plus 1pt}

\bibitem{SLM}
I.~Agol, K.~Bromberg, S.~Hensel, C.~Leininger, K.~Mann, Y.~Minsky
and R.~Roberts,
\href{https://slmath-production-assets.sfo3.digitaloceanspaces.com/ckeditor_assets/attachments/3299/Annual_Report_on_DMS-2424139_Web_Version-Compressed.pdf\#page=92}%
{\emph{Report on the program Topological and Geometric Structures in
Low Dimensions}}, in the 2025--26 Annual Report of the Simons Laufer
Mathematical Sciences Institute, 2026.

\bibitem{Best}
M.~Bestvina (ed.),
\href{https://www.math.utah.edu/~bestvina/eprints/questions.pdf}%
{\emph{Questions in geometric group theory}}, August 2000 revision.

\bibitem{BBKL}
M.~Bestvina, K.~Bromberg, A.~E.~Kent and C.~J.~Leininger,
\emph{Undistorted purely pseudo-Anosov groups},
J. Reine Angew. Math. \textbf{760} (2020), 213--227.
\arx{1608.01583}.

\bibitem{BZ}
F.~Bonahon and X.~Zhu,
\emph{The metric space of geodesic laminations on a surface II:
small surfaces}, Geom. Topol. Monogr. \textbf{7} (2004), 509--547.
\arx{math/0308268}.

\bibitem{Bow}
B.~H.~Bowditch,
\href{https://doi.org/10.1007/s00222-007-0081-y}{\emph{Tight geodesics
in the curve complex}}, Invent. Math. \textbf{171} (2008), 281--300.

\bibitem{DS}
W.~Dicks and M.~Sakuma,
\emph{On hyperbolic once-punctured-torus bundles III:
comparing two tessellations of the complex plane},
Topology Appl. \textbf{157} (2010), 1873--1899. \arx{0811.1678}.

\bibitem{DD}
S.~Dowdall, M.~G.~Durham, C.~J.~Leininger, J.~Russell and A.~Sisto,
\emph{Hierarchically hyperbolic surface-by-surface groups},
\arx{2609.40240} (2026).

\bibitem{DKL}
S.~Dowdall, A.~E.~Kent and C.~J.~Leininger,
\emph{Pseudo-Anosov subgroups of fibered $3$-manifold groups},
Groups Geom. Dyn. \textbf{8} (2014), 1247--1282. \arx{1208.2495}.

\bibitem{FM}
B.~Farb and L.~Mosher,
\emph{Convex cocompact subgroups of mapping class groups},
Geom. Topol. \textbf{6} (2002), 91--152. \arx{math/0106190}.

\bibitem{FW}
S.~Friedl and H.~Wilton,
\emph{The membership problem for $3$-manifold groups is solvable},
Algebr. Geom. Topol. \textbf{16} (2016), 1827--1850. \arx{1401.2648}.

\bibitem{GKS}
C.~Geske, A.~Kjuchukova and J.~L.~Shaneson,
\emph{Signatures of topological branched covers}, \arx{1901.05858v3}.

\bibitem{HS}
M.~Hagen and A.~Sisto,
\emph{Some examples of separable convex-cocompact subgroups},
\arx{2206.11084} (2022).

\bibitem{Ham}
U.~Hamenst\"adt,
\emph{Word hyperbolic extensions of surface groups},
\arx{math/0505244} (2005).

\bibitem{HRW}
X.~H.~Han, Z.~Rao and J.~Wan,
\emph{Counting surface subgroups in cusped hyperbolic $3$-manifolds},
\arx{2602.20098v2} (2026).

\bibitem{Kap}
M.~Kapovich,
\emph{On normal subgroups in the fundamental groups of complex surfaces},
\arx{math/9808085} (1998).

\bibitem{Shadows}
A.~E.~Kent and C.~J.~Leininger,
\emph{Shadows of mapping class groups: capturing convex cocompactness},
Geom. Funct. Anal. \textbf{18} (2008), 1270--1325. \arx{math/0505114}.

\bibitem{KL}
A.~E.~Kent and C.~J.~Leininger,
\emph{Atoroidal surface bundles}, \arx{2405.12067v2} (2026),
to appear in Ann. of Math.

\bibitem{KLstructure}
A.~E.~Kent and C.~J.~Leininger,
\href{https://people.math.wisc.edu/~aekent2/non-structured-atoroidal.pdf}%
{\emph{Atoroidal surface bundles lacking structure}},
preprint, March 2026.

\bibitem{KLS}
A.~E.~Kent, C.~J.~Leininger and S.~Schleimer,
\emph{Trees and mapping class groups},
J. Reine Angew. Math. \textbf{637} (2009), 1--21. \arx{math/0611241}.

\bibitem{Kot}
D.~Kotschick,
\emph{On regularly fibered complex surfaces},
Geom. Topol. Monogr. \textbf{2} (1999), 291--298.
\arx{math/9911255}.

\bibitem{LMR}
J.-F.~Lafont, N.~Miller and L.~Ruffoni,
\emph{On signatures of the atoroidal bundles of Kent--Leininger},
\arx{2410.18029} (2024).

\bibitem{LRS}
J.-F.~Lafont, Z.~Rao and H.~Sun,
\emph{Surface subgroups with prescribed finite quotients},
\arx{2611.13458v2} (2026).

\bibitem{Lyt}
A.~Lytchak,
\href{https://doi.org/10.1142/9789814261173_0007}%
{\emph{Singular Riemannian foliations on spaces without conjugate points}},
Proc. VIII Int. Colloq. Differential Geometry (2009), 75--82.

\bibitem{MM}
H.~A.~Masur and Y.~N.~Minsky,
\emph{Geometry of the complex of curves I: hyperbolicity},
Invent. Math. \textbf{138} (1999), 103--149. \arx{math/9804098}.

\bibitem{McM}
C.~T.~McMullen,
\href{https://people.math.harvard.edu/~ctm/papers/home/text/papers/lc/lc.pdf}%
{\emph{Local connectivity, Kleinian groups and geodesics on the blowup
of the torus}}, Invent. Math. \textbf{146} (2001), 35--91.

\bibitem{Reid}
A.~W.~Reid,
\href{https://math.rice.edu/~ar99/surface_modg.pdf}%
{\emph{Surface subgroups of mapping class groups}},
Proc. Sympos. Pure Math. \textbf{74} (2006).

\bibitem{Ryang}
J.~Ryang,
\emph{Pseudo-Anosov subgroups of surface bundles over tori},
\arx{2505.07848} (2025).

\bibitem{Thurston}
W.~P.~Thurston,
\href{https://library.slmath.org/books/gt3m/PDF/3.pdf}%
{\emph{The geometry and topology of three-manifolds}},
Chapter 3, Princeton lecture notes, electronic edition, 2002.

\bibitem{Viro}
O.~Ya.~Viro,
\href{https://math.stonybrook.edu/~oleg/math/papers/1984-SignRazvNakr.pdf}%
{\emph{Signature of a branched covering}},
Mat. Zametki \textbf{36} (1984), 549--557.
English translation, Math. Notes \textbf{36} (1984), 772--776.

\bibitem{Zeg}
A.~Zeghib,
\href{https://perso.ens-lyon.fr/zeghib/Subsystems.pdf}%
{\emph{Subsystems of Anosov systems}},
Amer. J. Math. \textbf{117} (1995), 1431--1448.

\end{thebibliography}
\end{document}